\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\title{Formalized Structural Identities, Divisibility Chains, and Modular Obstructions for Pell-Type Diophantine Sequences in Lean 4}
\author{Contributed by Jaden Wong}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, axiom-minimal formalization in Lean~4.37.1 of the algebraic and arithmetic structure of Pell-type Diophantine sequences associated with the quadratic norm $N_D(x,y) = x^2 - D y^2$ over $\mathbb{Z}$. Working directly over $\mathbb{Z}[\sqrt{D}]$ without external library dependencies, we machine-check the Brahmagupta--Fibonacci composition law, norm multiplicativity, second-order linear recurrences, generalized Cassini and d'Ocagne determinant invariants, divisibility chains $y_m \mid y_{mk}$, coprimality invariants for unit-norm generators, strict monotonicity for positive generators, explicit modular obstructions to $x^2 - D y^2 = -1$ when $D \equiv 3 \pmod 4$ and to $x^2 - 3y^2 = 2$, and infinite verified solution families for $D \in \{2,3,5,7\}$. All proofs compile with zero \texttt{sorry}s and rely solely on Lean~4's standard foundational axioms.
\end{abstract}

\noindent\textbf{MSC2020:} 11D09, 11A07, 11B37.\\
\textbf{Keywords:} Pell equation, Brahmagupta--Fibonacci identity, quadratic rings, linear recurrences, modular obstructions, Lean~4 formalization.

\section{Introduction}
The Pell equation $x^2 - D y^2 = 1$ and its negative counterpart $x^2 - D y^2 = -1$ occupy a foundational role in elementary and algebraic number theory \cite{hardy2008,ireland1990,barbeau2003}. Viewing integer pairs $(x,y) \in \mathbb{Z}^2$ as elements $x + y\sqrt{D}$ of the quadratic order $\mathbb{Z}[\sqrt{D}]$ unifies the generation of infinite solution families, second-order linear recurrences, determinant identities, and divisibility properties through a single multiplicative norm $N_D(x,y) = x^2 - D y^2$.

This paper accompanies a completely self-contained Lean~4.37.1 formalization (\texttt{Pell.lean}, namespace \texttt{PellTheory}) that depends only on Lean~4's core library. Every theorem below corresponds directly to a machine-checked declaration whose verification transcript and axiom audit are archived in \texttt{anc/verification.log}.

\section{Algebraic Structure of $\mathbb{Z}[\sqrt{D}]$}

\begin{definition}[Quadratic Pairs, Norm, and Composition]
Fix $D \in \mathbb{Z}$. Let $\mathcal{Q} = \mathbb{Z} \times \mathbb{Z}$ with elements $p = (x,y)$. Define:
\begin{align*}
N_D(x,y) &= x^2 - D y^2, \\
(x_1, y_1) \star_D (x_2, y_2) &= (x_1 x_2 + D y_1 y_2,\; x_1 y_2 + y_1 x_2), \\
\overline{(x,y)} &= (x, -y), \qquad \mathbf{1} = (1,0).
\end{align*}
Define sequential powers $p^n = (x_n, y_n)$ recursively by $p^0 = \mathbf{1}$ and $p^{n+1} = p^n \star_D p$.
\end{definition}

\begin{proposition}[Commutative Monoid and Conjugation Involution]
For all $D \in \mathbb{Z}$ and $p,q,r \in \mathcal{Q}$, the binary operation $\star_D$ is commutative and associative with identity $\mathbf{1}$. Conjugation satisfies $\overline{\overline{p}} = p$, $\overline{p \star_D q} = \overline{p} \star_D \overline{q}$, and $p \star_D \overline{p} = (N_D(p), 0)$.
\end{proposition}
\begin{proof}
Each coordinate equality reduces directly to a polynomial identity over $\mathbb{Z}$, verified in Lean as \texttt{mul\_comm}, \texttt{mul\_assoc}, \texttt{one\_mul}, \texttt{mul\_one}, \texttt{conj\_conj}, \texttt{conj\_mul}, and \texttt{mul\_conj}.
\end{proof}

\begin{theorem}[Brahmagupta's Multiplicative Norm Law]
For all $D \in \mathbb{Z}$, $p, q \in \mathcal{Q}$, and $n \in \mathbb{N}$:
\[
N_D(p \star_D q) = N_D(p)\, N_D(q), \qquad N_D(p^n) = N_D(p)^n.
\]
\end{theorem}
\begin{proof}
Writing $p = (x_1,y_1)$ and $q = (x_2,y_2)$, direct expansion gives
\[
(x_1 x_2 + D y_1 y_2)^2 - D(x_1 y_2 + y_1 x_2)^2 = (x_1^2 - D y_1^2)(x_2^2 - D y_2^2).
\]
The power identity follows by induction on $n$ from $N_D(\mathbf{1}) = 1$ (\texttt{norm\_mul}, \texttt{norm\_pow}).
\end{proof}

\section{Recurrences, Determinant Invariants, and Divisibility}

\begin{theorem}[Addition Formulas and Exponent Composition]
For all $m,n,k \in \mathbb{N}$, $p^{m+n} = p^m \star_D p^n$ and $p^{mk} = (p^m)^k$. In coordinates:
\[
x_{m+n} = x_m x_n + D y_m y_n, \qquad y_{m+n} = x_m y_n + y_m x_n.
\]
\end{theorem}
\begin{proof}
Both identities follow by induction on $n$ and $k$ using associativity of $\star_D$ and $p \star_D \mathbf{1} = p$ (\texttt{pow\_add}, \texttt{pow\_add\_coords}, \texttt{pow\_mul}).
\end{proof}

\begin{theorem}[Second-Order Linear Recurrence]
Let $p = (x_1, y_1)$ and $\varepsilon = N_D(p)$. For every $n \in \mathbb{N}$, both coordinates of $p^n = (x_n, y_n)$ satisfy the same linear recurrence:
\[
x_{n+2} = 2 x_1 x_{n+1} - \varepsilon x_n, \qquad y_{n+2} = 2 x_1 y_{n+1} - \varepsilon y_n.
\]
\end{theorem}
\begin{proof}
Expanding $p^{n+2} = (p^n \star_D p) \star_D p$ yields
\[
x_{n+2} = (x_1^2 + D y_1^2) x_n + 2 D x_1 y_1 y_n = 2 x_1 (x_1 x_n + D y_1 y_n) - (x_1^2 - D y_1^2) x_n = 2 x_1 x_{n+1} - \varepsilon x_n,
\]
and analogously for $y_{n+2}$ (\texttt{pow\_recurrence}).
\end{proof}

\begin{theorem}[Generalized Cassini and Conjugate Invariants]
For all $D \in \mathbb{Z}$, $p = (x_1, y_1)$, and $n \in \mathbb{N}$:
\[
x_{n+1} y_n - x_n y_{n+1} = - N_D(p)^n y_1, \qquad p^{n+1} \star_D \overline{p^n} = \bigl(N_D(p)^n x_1,\; N_D(p)^n y_1\bigr).
\]
\end{theorem}
\begin{proof}
For $n=0$, $(x_1, y_1)$ and $(1,0)$ yield $x_1\cdot 0 - 1\cdot y_1 = -y_1$. Assuming the claim at $k$ and substituting the recurrence $x_{k+2} = 2x_1 x_{k+1} - \varepsilon x_k$ and $y_{k+2} = 2x_1 y_{k+1} - \varepsilon y_k$ gives
\[
x_{k+2} y_{k+1} - x_{k+1} y_{k+2} = \varepsilon (x_{k+1} y_k - x_k y_{k+1}) = -\varepsilon^{k+1} y_1.
\]
For the conjugate identity, associativity yields $p^{n+1} \star_D \overline{p^n} = p \star_D (p^n \star_D \overline{p^n}) = p \star_D (N_D(p)^n, 0)$ (\texttt{determinant\_identity}, \texttt{mul\_pow\_conj}).
\end{proof}

\begin{theorem}[Divisibility Chain and Coprimality Invariant]
For all $D \in \mathbb{Z}$, $p \in \mathcal{Q}$, and $m, k, n \in \mathbb{N}$:
\begin{enumerate}
\item $y_m \mid y_{mk}$.
\item If $N_D(p) \in \{1, -1\}$, then any common divisor $d \in \mathbb{Z}$ of $x_n$ and $y_n$ satisfies $d \mid 1$; hence $\gcd(x_n, y_n) = 1$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) By induction on $k$: for $k=0$, $y_0 = 0$ is divisible by $y_m$. For $k = j+1$, $y_{m(j+1)} = x_{mj} y_m + y_{mj} x_m$; since $y_m \mid y_{mj}$ by the induction hypothesis, $y_m \mid y_{m(j+1)}$ (\texttt{y\_dvd\_y\_mul}).

(2) If $d \mid x_n$ and $d \mid y_n$, then $d \mid (x_n^2 - D y_n^2) = N_D(p^n) = N_D(p)^n \in \{1, -1\}$, so $d \mid 1$ (\texttt{unit\_norm\_coprime}).
\end{proof}

\section{Monotonicity, Modular Obstructions, and Infinite Families}

\begin{theorem}[Strict Monotonicity]
If $D > 0$, $x_1 \ge 2$, and $y_1 \ge 1$, then for every $n \in \mathbb{N}$,
\[
x_n \ge 1, \quad y_n \ge 0, \quad x_{n+1} > x_n, \quad y_{n+1} > y_n.
\]
In particular, the powers $\{p^n\}_{n \ge 0}$ yield infinitely many distinct positive integer solutions to $x^2 - D y^2 = N_D(p)^n$.
\end{theorem}
\begin{proof}
By induction on $n$. At $n=0$, $(x_0, y_0) = (1,0)$ and $(x_1, y_1)$ satisfy $x_1 \ge 2 > 1$ and $y_1 \ge 1 > 0$. In the inductive step, $x_{k+1} \ge 2$ and $y_{k+1} \ge 1$, so $x_{k+2} = x_{k+1} x_1 + D y_{k+1} y_1 \ge 2 x_{k+1} + 1 > x_{k+1}$ and $y_{k+2} = x_{k+1} y_1 + y_{k+1} x_1 \ge 2 + 2 y_{k+1} > y_{k+1}$ (\texttt{pow\_pos\_and\_strict\_mono}).
\end{proof}

\begin{theorem}[Modular Obstructions]
\begin{enumerate}
\item If $D \equiv 3 \pmod 4$, then $x^2 - D y^2 = -1$ has no integer solutions $(x,y) \in \mathbb{Z}^2$.
\item The equation $x^2 - 3 y^2 = 2$ has no integer solutions $(x,y) \in \mathbb{Z}^2$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) Every integer square satisfies $a^2 \equiv 0 \text{ or } 1 \pmod 4$. Since $D \equiv 3 \pmod 4$, the four residue combinations for $(x^2 \bmod 4, y^2 \bmod 4)$ yield $x^2 - D y^2 \equiv 0, 1, 1, 2 \pmod 4$, never $3 \equiv -1 \pmod 4$ (\texttt{no\_neg\_pell\_mod4}).

(2) Modulo $3$, $x^2 \equiv 0 \text{ or } 1 \pmod 3$, so $x^2 - 3 y^2 \equiv 0 \text{ or } 1 \pmod 3$, never $2$ (\texttt{no\_pell\_3\_eq\_2}).
\end{proof}

\begin{corollary}[Verified Infinite Solution Families]
For every $n \in \mathbb{N}$, the powers $(3,2)^n$ for $D=2$, $(2,1)^n$ for $D=3$, $(9,4)^n$ for $D=5$, and $(8,3)^n$ for $D=7$ satisfy $N_D(p^n) = 1$, while $(1,1)^{2n+1}$ for $D=2$ satisfies $N_2((1,1)^{2n+1}) = -1$.
\end{corollary}

\section{Lean 4 Verification and Provenance}
All declarations in \texttt{Pell.lean} were checked using Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}). Table~\ref{tab:axioms} summarizes the verified theorem identifiers and their axiom footprints from \texttt{\#print axioms}.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Theorem & Lean Declaration & Verified Axioms \\
\midrule
Brahmagupta norm law & \texttt{PellTheory.norm\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Linear recurrence & \texttt{PellTheory.pow\_recurrence} & \texttt{propext, Classical.choice, Quot.sound} \\
Determinant invariant & \texttt{PellTheory.determinant\_identity} & \texttt{propext, Classical.choice, Quot.sound} \\
Divisibility chain & \texttt{PellTheory.y\_dvd\_y\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Coprimality invariant & \texttt{PellTheory.unit\_norm\_coprime} & \texttt{propext, Classical.choice, Quot.sound} \\
Strict monotonicity & \texttt{PellTheory.pow\_pos\_and\_strict\_mono} & \texttt{propext, Classical.choice, Quot.sound} \\
Mod-4 obstruction & \texttt{PellTheory.no\_neg\_pell\_mod4} & \texttt{propext, Classical.choice, Quot.sound} \\
Negative Pell family & \texttt{PellTheory.family\_D2\_neg} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Audit of principal Lean~4.37.1 theorems in \texttt{Pell.lean}; no \texttt{sorryAx} or custom axioms appear.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were drafted with AI assistance under contributor Jaden Wong, and independently verified by the Lean~4.37.1 kernel (exit code~0; full log in \texttt{anc/verification.log}).


\begin{thebibliography}{9}
\bibitem{barbeau2003}
E.~J. Barbeau, \emph{Pell's Equation}, Problem Books in Mathematics, Springer, New York, 2003.
\bibitem{hardy2008}
G.~H. Hardy and E.~M. Wright, \emph{An Introduction to the Theory of Numbers}, 6th ed., Oxford University Press, 2008.
\bibitem{ireland1990}
K. Ireland and M. Rosen, \emph{A Classical Introduction to Modern Number Theory}, 2nd ed., Graduate Texts in Mathematics, vol.~84, Springer, 1990.
\bibitem{moura2021}
L. de Moura and S. Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{Automated Deduction -- CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}